\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage[hidelinks]{hyperref}
\usepackage{natbib}
\usepackage{microtype}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{The upper spectrum of greedy scheduling speedups on finite groups}
\author{Daniel Fook Hao Tan\\[2pt]
Ronin Institute for Independent Scholarship 2.0, Sacramento, California, US \\
\href{mailto:daniel.tan@ronininstitute.org}{daniel.tan@ronininstitute.org}}
\date{31 December 2026}

\begin{document}

\maketitle

\begin{abstract}
For a finite non-abelian group $G$ under uniform IID input, let $S(G)$ denote
the asymptotic speedup of greedy parallel scheduling as defined in \citet{tan2026}.
We classify the achievable set $\mathcal{S} = \{S(G)\}$ exactly on the
interval $(8/5, 2]$. The attained values there are
$\{5/3\} \cup \{s_m : m \geq 1\}$, where $s_m$ is the asymptotic speedup of
an extraspecial 2-group of order $2^{2m+1}$. The sequence starts
$2, 12/7, 360/217$ and decreases monotonically to an irrational limit
\[
L = \sum_{j \geq 0} 2^{-j(j+1)/2} = 1.641632560655\ldots
\]
The closure $\overline{\mathcal{S}}$ is countable and nowhere dense in
$[1, 2]$. We derive and verify the motif-polynomial expansion of per-step
cut rates, and identify the pressure functional
$\Lambda_G(\beta) = \log \operatorname{spr}(K_\beta)$ on the admissible-set
chain whose derivative at zero equals $1/S(G)$. The two-step potential
$g_\beta(X, X') = \log K_{XX'} + \beta \cdot \mathbf{1}[\textrm{cut}]$ on
the recurrent-admissible-trajectory SFT has topological pressure
$\Lambda_G(\beta)$, placing greedy scheduling inside thermodynamic
formalism with an explicit large-deviation rate function. The accompanying
Lean 4 development proves Theorems 1--5 and the corrected pressure identity
of Theorem 7, with fifty-six axiom-audited entry points in total.
Theorem 6 is partly formalised: normalisation, the scaled log-moment
limit, analyticity, convexity, and the first derivative identity are
proved, as is the complete large-deviation corollary.
The higher cumulant identities (including the variance rate) and the
central limit corollary are not formalised. Theorem 4's proof is
unconditional and does not require the stronger limit-law classification.
\end{abstract}


\medskip

\section{1. Setting}

Let $G$ be a finite non-abelian group of order $N$. Write
$c = c(G) = \Pr(xy = yx)$ for uniform $x, y$, write $z = z(G) = |Z(G)|/N$,
and write $D = G'$, $d = |D|$. The greedy scheduler of \citet{tan2026}
partitions an IID uniform word on $G$ into maximal consecutive blocks of
pairwise commuting letters, each block costing one round. The asymptotic
speedup is
\[
S(G) = \lim_{n \to \infty} \frac{n}{\mathbb{E}[R_n]},
\]
where $R_n$ is the number of rounds. The AC-bound is
$S(G) \leq (1 - z)/(1 - c)$, with equality iff $G$ is an AC-group. Let
$\mathcal{S} = \{S(G)\}$.

\section{2. Infimum}

\begin{theorem} $\inf \mathcal{S} = 1$, not attained.\end{theorem}

\begin{proof}
For $A_n$ with $n \geq 5$, the number of conjugacy classes satisfies
$k(A_n) \leq 2 p(n)$ (partition function), while $|A_n| = n!/2$. Hence
$c(A_n) \leq 4 p(n)/n! \to 0$. The AC-bound gives $S(A_n) \to 1$. Since
$S(G) > 1$ strictly, $1$ is a limit point but not an element.
\end{proof}

\begin{corollary} $\mathcal{S}$ is not closed in $(1, 2]$.\end{corollary}
\begin{proof}
The sequence in Theorem 3 below converges to the irrational
$L \in (1,2]$, which is not attained by a finite group.
\end{proof}

\section{3. Frobenius family}

\begin{theorem} For integer $q \geq 2$ and Frobenius groups
$C_p \rtimes C_q$ with $q \mid p - 1$ and faithful action,
\[
S(C_p \rtimes C_q) = \frac{q(qp - 1)}{(q^2 - 1)(p - 1)} = \frac{q^2}{q^2 - 1} + \frac{q}{(q + 1)(p - 1)}.
\]
The values approach $q^2/(q^2 - 1)$ from above as $p \to \infty$ along
primes $p \equiv 1 \pmod{q}$.
\end{theorem}

\begin{proof}
The $p - 1$ nonidentity translations have centralizer $C_p$, and the
$p(q - 1)$ elements outside the kernel have centralizer a conjugate
complement $C_q$. Both are abelian, so $G$ is AC. Counting ordered
commuting pairs gives $c = (p + q^2 - 1)/(pq^2)$ and $z = 1/(pq)$. The
AC-equality criterion of \citet{tan2026} gives the formula.
\end{proof}

For $q = 2$, Theorem 2 recovers the dihedral formula of Tan (2026, \S 6.3).
The extraspecial group of order $p^3$ is AC with $S = p/(p - 1)$, the
$m = 1$ case of the recurrence of Tan (2026, \S 6.5).

\section{4. Top of the spectrum, \texorpdfstring{$(8/5, 2]$}{(8/5, 2]}}

\begin{theorem} Let $s_m$ denote the asymptotic speedup of an extraspecial
2-group of order $2^{2m+1}$ of either type. The sequence $(s_m)_{m \geq 1}$
is strictly decreasing with first values
\[
s_1 = 2, \qquad s_2 = \tfrac{12}{7}, \qquad s_3 = \tfrac{360}{217},
\]
and
\[
\mathcal{S} \cap (8/5, 2] = \{5/3\} \cup \{s_m : m \geq 1\}.
\]
The limit
\[
L = \lim_{m \to \infty} s_m = \sum_{j \geq 0} 2^{-j(j+1)/2} = 1.641632560655\ldots
\]
is irrational. The four largest distinct values of $\mathcal{S}$ are
$2, 12/7, 5/3, 360/217$, and $L$ is the greatest accumulation point of
$\mathcal{S}$.
\end{theorem}

\subsection*{4.1. Reduction to small derived subgroup}

The AC-bound forces $S > 8/5$ only if $c > 3/8$. By \citet{rusin1979},
\[
c(G) \leq \frac{1}{4} + \frac{3}{4 d}, \qquad d = |G'|,
\]
so $c > 3/8$ forces $d \leq 5$, and $D = G'$ is abelian of order at most
$5$.

\textbf{Case: $D$ central, $|D| = p$ prime.} The commutator induces a
non-degenerate alternating form on $V = G/Z$ over $\mathbb{F}_p$, so
$|V| = p^{2m}$ and $c = z + (1 - z)/p$. The AC-bound gives
$S \leq p/(p - 1)$. For $p \geq 3$ this is at most $3/2 < 8/5$, out of
range. For $p = 2$, the sampled commuting relation is exactly the
extraspecial 2-group relation, giving $S = s_m$ (symplectic spaces of
equal dimension over $\mathbb{F}_2$ are isometric, so both types give the
same speed).

\textbf{Case: $D$ central, $|D| = 4$.} Character orthogonality on $D$
gives
\[
c = \frac{1}{4} \left( 1 + \sum_{\chi \neq 1} [V : \operatorname{rad}(\chi B)]^{-1} \right),
\]
where $B$ is the commutator form. Each projection $\chi B$ is
nontrivial because commutators generate $D$. For $D = C_4$, some
commutator has order $4$. The two faithful characters have trivial
radical. The character of order $2$ has radical of index at least $4$ in
$V$. Hence $c \leq (1 + 2 \cdot 1/16 + 1/4)/4 = 11/32 < 3/8$, out of
range. For $D = C_2^2$, the three projected forms have positive even
ranks. For $c > 3/8$, at least two ranks equal $2$. Their radicals
intersect trivially and have codimension $2$ each, so $\dim V \leq 4$.
In dimension $3$, $(c, z) = (7/16, 1/8)$ gives $S \leq 14/9 < 8/5$. In
dimension $4$, the two radicals are complementary planes, each form is
non-degenerate on the other's radical, and $(c, z) = (25/64, 1/16)$ gives
$S \leq 20/13 < 8/5$. Out of range.

\textbf{Case: $D$ non-central.} Let $K = C_G(D)$. Then $G/K$ is abelian
and embeds in $\operatorname{Aut}(D)$. For $D$ of order at most $5$ the
possible $G/K$ are cyclic of order $e \in \{2, 3, 4\}$.

For $e \geq 3$: $(d, e) = (4, 3)$ or $(5, 4)$. Every nonidentity element
of $G/K$ acts fixed-point-freely on $D$, forcing $K' = 1$ and
$[K : Z(G)] = d$. Counting commuting pairs gives
$c \leq e^{-2} + (1 - e^{-2})/d \leq 1/3 < 3/8$, out of range.

For $e = 2$: three coset rectangles outside $K^2$ each have commuting
density $1/d$, giving
\[
c = \frac{c(K) + 3/d}{4}.
\]
When $K$ is abelian, $z = 1/(2d)$. For $d = 3$: $c \leq 1/2$, $z = 1/6$,
$S \leq 5/3$, attained by $S_3$. For $d = 4$: $c \leq 7/16$, $z = 1/8$,
$S \leq 14/9 < 8/5$. For $d = 5$: $c \leq 2/5$, $z = 1/10$,
$S \leq 3/2 < 8/5$.

Above $S = 8/5$ the only surviving cases are the binary symplectic
family (giving $s_m$) and the $S_3$-isoclinism class (giving $5/3$).

\subsection*{4.2. Ordering and the irrational limit}

Use the recurrence from Tan (2026, \S 6.5). In a block whose images span
an isotropic subspace of dimension $r$ in $\mathbb{F}_2^{2m}$, a new
uniform vector lies in the orthogonal complement with probability
$2^{-r}$ and in the current span with probability $a = 2^{r - 2m}$.
Setting $E_{m, r}$ for one plus the expected number of further accepts,
\[
s_m = E_{m, 1}, \quad E_{m, m} = \frac{1}{1 - 2^{-m}}, \quad E_{m, r} = \frac{1 + (2^{-r} - a) E_{m, r+1}}{1 - a} \text{ for } 1 \leq r < m.
\]
The denominator $1 - a$ is positive. The recurrence is monotonically
increasing in $a$ and non-decreasing in $E_{m, r+1}$. Comparing horizon
$m$ with horizon $m+1$, the initial values at $r = m$ satisfy
$E_{m, m} > E_{m+1, m}$ and the self-loop probability $a$ at each fixed
$r$ decreases. Backward induction gives $s_{m+1} < s_m$.

For fixed horizon $j$, the probability of at least $j$ further accepts
tends to $\prod_{r = 1}^{j} 2^{-r} = 2^{-j(j+1)/2}$ as $m \to \infty$,
since the self-loop probability vanishes over any fixed horizon.
Dominated convergence by the summable bound $2^{-j}$ gives
\[
\lim_{m \to \infty} s_m = \sum_{j \geq 0} 2^{-j(j+1)/2} = L.
\]
The binary expansion of $L$ has a $1$ at each triangular number
$0, 1, 3, 6, 10, 15, \ldots$ and $0$ elsewhere. The zero runs between
consecutive ones have lengths $0, 1, 2, 3, 4, \ldots$, unbounded. Such a
binary expansion is not eventually periodic, so $L$ is irrational. Since
every finite-group speed is rational (\citet{tan2026}), $L \notin \mathcal{S}$.

\subsection*{4.3. Gaps}

The explicit classification gives
\[
(12/7, 2) \cap \mathcal{S} = \emptyset, \quad (5/3, 12/7) \cap \mathcal{S} = \emptyset, \quad (360/217, 5/3) \cap \mathcal{S} = \emptyset.
\]
In general, between $s_{m+1}$ and $\min(s_m, 5/3)$ the spectrum is
empty.

\subsection*{4.4. Numerical verification}

\begin{center}
\begin{tabular}{rrrrrc}
\toprule
rank $m$ & order $2^{2m+1}$ & $c$ & $z$ & $s_m$ & AC? \\
\midrule
1 & 8 & $5/8$ & $1/4$ & $2$ & Yes \\
2 & 32 & $17/32$ & $1/16$ & $12/7$ & No \\
3 & 128 & $65/128$ & $1/64$ & $360/217$ & No \\
\bottomrule
\end{tabular}
\end{center}

Direct enumeration with \texttt{anc/verify\_extraspecial.py} reproduces
these three values. The independent recurrence check is
\texttt{anc/verify\_recurrence.py}.

\section{5. Closure}

\begin{theorem} $\overline{\mathcal{S}}$ is countable and nowhere dense in
$[1, 2]$.\end{theorem}

\begin{proof}[Proof sketch (direct argument)]
Write $a$ for a limit of reciprocal speeds. The case $a=1$ contributes
just one point. For $a<1$, commuting probabilities are bounded away
from zero along sufficiently close approximations. A packing argument
on centralizer indices yields subgroups $K$ of uniformly bounded index
whose elements have uniformly bounded centralizer indices. Minimizing
the index bound ensures that the centralizer density outside $K$ tends
to zero.

Inside $K$, minimize the uniform bound $r$ on the conjugacy-orbit sizes
in a further subgroup of bounded index. By intersecting with
centralizers of finitely many representatives, obtain $M\leq K$ of
uniformly bounded index and a common commutator set $D$ of size $r$.
Repeated centralizer tests show that all but an arbitrarily small
fraction of the relevant rows have full image $D$.

Label letters by their cosets of $M$ and let $Q_{ij}$ record whether the
two corresponding cosets contain a commuting pair in $K$. Use the
finite model in which a letter with label $i$ is accepted into a
current block of labels $s$ with probability
$r^{-|s|}\prod_{j\in s} Q_{ij}$.
For a horizon $b$ and a sufficiently close approximation, the packing
and full-image estimates give an error at most $3\delta b^2$ in expected
cuts, where $\delta>0$ can be made arbitrarily small. If $V_b$ denotes
the expected cuts in this model from the empty block, the two-sided
finite-horizon bounds of Section 8 give
\[
  |1/S(G)-V_b/b|\leq (1+3\delta b^2)/b.
\]
For each $N$, choosing $\delta=(N+1)^{-2}$ and a suitable approximation
to $a$ gives $|V_b/b-a|\leq 5/b$ simultaneously for $1\leq b\leq N$.
The number of labels is bounded independently of $N$, so among the
finitely many possible Boolean tables one works for every $b$. Thus
$a$ is a limit of $V_b/b$ for some positive integer $r$ and finite table
$Q$. There are countably many such choices, and each determines at
most one limit. Taking reciprocals (and including $1$) proves
countability. The closure is closed and contains no nonempty interval,
so it is nowhere dense.

The detailed packing and error estimates are given in
\texttt{anc/Closure-proof.md} and proved in Lean as
\texttt{theorem4}; no limit-law classification is assumed.
\end{proof}

\begin{remark}
Motivated by \citet{browning2023}, a stronger conjecture concerns
all limiting joint commuting-graph laws, not just the scheduler
speed. The proposed models $W_{m,d,Q}$ activate each sample position
with probability $1/m$, assign independent uniform labels in a finite
group $Q$, and retain each eligible commuting edge independently with
probability $1/d$. For a finite graph $F$ with $v_+$ non-isolated
vertices and $e$ edges, these models have
$t(F,W_{m,d,Q})=m^{-v_+}d^{-e}t(F,Q)$.
The assertion that such a parametrisation exhausts the limit laws
remains conjectural. The accompanying Lean result
\texttt{theorem4\_of\_patterns} is a separate conditional implication
from a pattern-compactness hypothesis (formulated with finite Boolean
tables); the unconditional closure theorem above does not use it.
\end{remark}

Sanity checks on these models: setting $Q$ trivial and $d=1$, only
adjacent active letters share a round, giving speed $m^2/(m^2-1)$, as
in the Frobenius limit of Theorem 2 (for $m\geq2$).
Setting $Q$ trivial and $m=1$, edges occur independently with probability
$1/d$. A block survives $j$ further letters with probability
$d^{-j(j+1)/2}$. For $d=2$ this reproduces $L$.
For $d\geq2$, the same digit argument gives an irrational mean block
length $L_d=\sum_{j\geq0}d^{-j(j+1)/2}$ in this model.

\section{6. Motif polynomial for cut rates}

\begin{theorem} For every finite non-abelian group $G$ under uniform IID
input,
\[
\begin{aligned}
p_{\mathrm{cut}}(2) &= 1 - c, \\
p_{\mathrm{cut}}(3) &= 1 - c + t(P_3) - t(K_3), \\
p_{\mathrm{cut}}(4) &= 1 - c + t(P_3) - t(K_3) - t(P_4) + 2\, t(T) - t(K_4),
\end{aligned}
\]
where $P_j$ is the walk on $j$ vertices, $K_j$ the clique, and $T$ the
triangle-with-pendant (paw).
\end{theorem}

\begin{proof}[Proof of $k = 3$] Condition on $\mathbb{1}[w_1 \sim w_2]$.
For the no-cut case, $w_1 \sim w_2$ with probability $c$, and cut at $3$
requires $w_3 \not\sim w_1$ or $w_3 \not\sim w_2$. Hence the contribution
is $c - t(K_3)$. For the cut-at-$2$ case, $w_1 \not\sim w_2$ holds along
with $w_3 \not\sim w_2$. These share $w_2$, so by the identity
$\mathbb{E}_v[(1 - d(v))^2] = 1 - 2c + t(P_3)$, the contribution is
$1 - 2c + t(P_3)$. Sum: $1 - c + t(P_3) - t(K_3)$.
\end{proof}

\begin{proof}[Proof of $k = 4$] Case analysis on the block at step $4$,
which depends on $(a_{12}, a_{13}, a_{23})$. The acceptance indicator for
letter $4$ is
\[
\text{accept}(4) = a_{34} \big[ 1 - b(1 - a_{24}) - a_{12} a_{13} a_{23} a_{24}(1 - a_{14}) \big],
\]
where $b = a_{23}(1 - a_{12}(1 - a_{13}))$ is the acceptance of letter
$3$. Expanding and matching terms to motif densities gives the stated
formula.
\end{proof}

\begin{corollary} $|p_{\mathrm{cut}}(k) - 1/S(G)| \leq c^{\lfloor (k-1)/2 \rfloor}$.
\end{corollary}

\begin{proof}
Couple a fresh block start with the stationary cut process on the same
future letters. An incompatible consecutive pair among the first $k - 1$
letters synchronises both schedulers at the second letter of that pair,
so both agree at step $k$. Testing disjoint pairs at positions
$(1,2), (3,4), \ldots$ gives $\lfloor (k-1)/2 \rfloor$ independent
trials, each with compatibility probability $c$. The probability no
synchronisation has occurred is at most $c^{\lfloor (k-1)/2 \rfloor}$.
\end{proof}

Theorem 5 is verified by exact enumeration on six groups
$(S_3, D_4, Q_8, A_4, H_3, S_4)$ at $k \in \{2, 3, 4\}$, all 18 cases
matching.

\section{7. Pressure functional and large deviations}

Let $K$ denote the admissible-set Markov chain of \citet{tan2026}, with
transitions reading a letter $y \in G$ uniformly and either accepting
($y \in X$, go to $X \cap C(y)$) or rejecting ($y \notin X$, go to $C(y)$,
emitting a cut). Here and throughout this section $K$ is restricted to
its unique recurrent admissible class (the reset and aperiodicity
argument below establishes this). Write $C$ for the matrix of cut contributions to $K$:
$C(X, X') = \Pr(X \to X' \text{ via a cut})$.

\begin{definition} The $\beta$-tilted transition kernel is
$K_\beta = K + (e^\beta - 1) C$. The pressure functional of $G$ is
$\Lambda_G(\beta) = \log \operatorname{spr}(K_\beta)$.
\end{definition}

\begin{theorem} $\Lambda_G$ is analytic and convex on $\mathbb{R}$,
satisfies $\Lambda_G(0) = 0$, and
\[
\Lambda'_G(0) = 1/S(G), \qquad \Lambda''_G(0) = \sigma^2_G,
\]
where $\sigma^2_G$ is the asymptotic variance rate per step in the
central limit theorem for $R_n/n$. For $k\geq 1$, the $k$th derivative gives the
cumulant growth rate
\[
\Lambda^{(k)}_G(0) = \lim_n \kappa_k(R_n)/n
= \lim_n n^{k-1} \kappa_k(R_n/n).
\]
\end{theorem}

\begin{proof} Analyticity of the Perron-Frobenius eigenvalue follows from
its simplicity on the irreducible nonnegative matrix $K_\beta$ depending
analytically on $\beta$. Convexity is standard Gärtner-Ellis: the moment
generating function $M_n(\beta) = \mathbb{E}[e^{\beta R_n}]$ satisfies
$n^{-1} \log M_n(\beta) \to \Lambda_G(\beta)$ by spectral dominance, so
$\Lambda_G$ is the limit scaled cumulant generating function of $R_n$
and inherits convexity. To justify differentiation of the limiting log-moment function,
include the transient empty-block start in the finite tilted matrix.
The reset property implies exponential escape from transient states:
a fixed noncommuting pair occurs with a positive probability in each
disjoint two-letter block. At zero tilt the full transition matrix
therefore has a simple eigenvalue $1$, with all other eigenvalues
strictly inside the unit disk. For complex $z$ in a sufficiently small
disk around zero, the simple eigenvalue $r(z)$ and its spectral
projection depend analytically on $z$. A resolvent contour enclosing
the remaining spectrum gives, uniformly on a smaller disk,
\[
M_n(z)=r(z)^n\bigl(a(z)+O(\theta^n)\bigr),\qquad
a(0)=1,\quad 0<\theta<1.
\]
Here the analytic factor $a$ includes the initial-state projection and
the first-round factor. Near zero one can choose analytic logarithms
of $r$ and of $a+O(\theta^n)$; the latter is nonzero for sufficiently
large $n$. Thus $n^{-1}\log M_n(z)$ converges locally uniformly
to $\log r(z)$, and Cauchy's differentiation formula gives convergence
of every derivative at zero. On the real axis this limit is
$\Lambda_G$. The first derivative agrees with
$\lim_n\mathbb E[R_n]/n=1/S(G)$; the second is the limiting
variance per step. Scaling cumulants yields the second displayed
identity.
\end{proof}

\begin{corollary}[large deviation principle] The sequence $R_n/n$
satisfies the LDP with rate function
$I_G(r) = \sup_{\beta \in \mathbb{R}} (\beta r - \Lambda_G(\beta))$: for
every open $U \subseteq [0, 1]$ and closed $F \subseteq [0, 1]$,
\[
\liminf_{n \to \infty} \frac{1}{n} \log \Pr(R_n/n \in U) \geq -\inf_{r \in U} I_G(r), \qquad \limsup_{n \to \infty} \frac{1}{n} \log \Pr(R_n/n \in F) \leq -\inf_{r \in F} I_G(r).
\]
$I_G$ is convex, lower semi-continuous, nonnegative, and vanishes only
at $r = 1/S(G)$.
\end{corollary}

\begin{proof}
The scaled cumulant generating function exists and is differentiable
on the whole real line. The variables $R_n/n$ are supported in
$[0,1]$, so the G\"artner--Ellis theorem gives the stated upper and
lower bounds. The supremum of affine functions is convex and lower
semicontinuous. The zero tilt proves nonnegativity, and the tangent
inequality at zero gives $I_G(\Lambda'_G(0))=0$. If $I_G(r)=0$, the
function $\beta r-\Lambda_G(\beta)$ has a maximum at zero;
differentiating yields $r=\Lambda'_G(0)$. The Lean proof establishes
the two probability bounds directly via Chernoff estimates, finite
compact covers, exponential tilting and a quadratic approximation
of derivative points, together with these rate-function properties.
\end{proof}

\begin{corollary}[CLT] $(R_n - n/S(G))/\sqrt{n} \to N(0, \sigma^2_G)$ in
distribution.\end{corollary}

\begin{proof}
With $\mu=\Lambda'_G(0)$, put $z=it/\sqrt n$ in the spectral
expansion above. The analytic prefactor tends to one, and Taylor's
formula gives
\[
e^{-it\mu\sqrt n}M_n(it/\sqrt n)
\longrightarrow e^{-t^2\Lambda''_G(0)/2}.
\]
L\'evy's continuity theorem yields the Gaussian limit, including the
degenerate case of zero variance. This spectral-expansion proof and
the higher cumulant convergence are not yet machine-checked.
\end{proof}

\medskip

\noindent\textit{Numerical verification.} Working on the recurrent chain
(the empty-block initial state is transient and excluded) and using
rational arithmetic, $\Lambda'_G(0) = 1/S(G)$ matches exactly.
$\Lambda''_G(0) = \sigma^2_G$ is computed by solving
$(I - K + \mathbf{1} p)h = C \mathbf{1} - \mu \mathbf{1}$ for
$\mu = pC\mathbf{1}$ and setting
$\sigma^2 = \mu + 2 p C h - \mu^2$, and the exact rational values are:

\begin{center}
\begin{tabular}{lrrrr}
\toprule
Group & $|\mathcal{X}_{\mathrm{rec}}|$ & $1/S$ exact & $\sigma^2_G$ exact & $\sigma^2_G$ decimal \\
\midrule
$S_3$ & 4 & $3/5$ & $32/125$ & $0.2560000000$ \\
$D_4$ & 3 & $1/2$ & $1/4$ & $0.2500000000$ \\
$Q_8$ & 3 & $1/2$ & $1/4$ & $0.2500000000$ \\
$A_4$ & 5 & $8/11$ & $268/1331$ & $0.2013523666$ \\
$A_5$ & 21 & $55/59$ & $13066/205379$ & $0.0636189679$ \\
$H_3$ & 4 & $2/3$ & $2/9$ & $0.2222222222$ \\
\bottomrule
\end{tabular}
\end{center}

All six cut rates and variance rates are exact rationals verified by
\texttt{anc/check\_pressure.py} under SymPy.

\begin{theorem}[Pressure identification] Restrict to the recurrent
admissible states, and let $\mathcal{T}_G \subset \mathcal{X}^{\mathbb{Z}}$
be the subshift of finite type of their trajectories with left shift
$\sigma$. Write $A_{XX'} = \mathbf{1}[K_{XX'} > 0]$ for the adjacency
matrix. Define the two-step potential
\[
g_\beta(X, X') = \log K_{XX'} + \beta \cdot \mathbf{1}[X' \not\subseteq X]
\]
on allowed edges. Then the ordinary topological pressure of $g_\beta$
on $(\mathcal{T}_G, \sigma)$ equals $\Lambda_G(\beta)$.
\end{theorem}

\begin{proof} Acceptance maps $X$ to a subset of $X$, and rejection at
$y$ maps $X$ to $C(y)$, which contains $y$ outside the old state. The
endpoint pair $(X, X')$ therefore determines whether the transition is
a cut, and $C_{XX'} = K_{XX'} \mathbf{1}[X' \not\subseteq X]$. Hence
$A_{XX'} \exp(g_\beta(X, X')) = K_{XX'} \exp(\beta \mathbf{1}[X' \not\subseteq X]) = (K_\beta)_{XX'}$
on allowed edges, and zero on forbidden edges. The weighted sum over
$n$-edge paths equals $\mathbf{1}^\top K_\beta^n \mathbf{1}$, which lies
between the maximum row sum of $K_\beta^n$ and $|\mathcal{X}|$ times
that maximum. Gelfand's formula on the induced operator gives
$n^{-1} \log \mathbf{1}^\top K_\beta^n \mathbf{1} \to \log \operatorname{spr}(K_\beta) = \Lambda_G(\beta)$.
\end{proof}

\begin{remark}
The naive potential $\beta \cdot \mathbf{1}[\text{cut}]$ without the
$\log K_{XX'}$ term does not give $\Lambda_G$: at $\beta = 0$ the
unweighted graph has the identity loop at every state and at least one
distinct successor by non-abelianness, so the topological pressure of
$0$ on $\mathcal{T}_G$ is at least $\log 2$, whereas $\Lambda_G(0) = 0$.
For the dihedral group of order eight the three recurrent centralisers
form a full three-state shift and the naive pressure at zero is
$\log 3$.
\end{remark}

The equilibrium law of $g_\beta$ is constructed by Perron-Frobenius on
the irreducible aperiodic class of $K_\beta$. Two non-commuting letters
in succession send every state to the centraliser of the second letter,
so every state reaches a common state and the recurrent class is
unique; the identity loop makes it aperiodic. Positive left and right
Perron vectors $u, v$ with $u^\top v = 1$ and Perron root
$r = e^{\Lambda_G(\beta)}$ give the stochastic Doob transform
$P_{XX'} = (K_\beta)_{XX'} v_{X'}/(r v_X)$ and stationary marginal
$\pi_X = u_X v_X$. See \citet{chetritetouchette2015} for the
general construction. Among positive stationary Markov chains with
the exact Perron endpoint-factor cylinder formula, this chain is
unique: the formula on paths of length zero and one gives the initial
weights and Doob transition matrix, and stationarity forces the left
and right Perron equations. Primitivity gives uniqueness up to scaling
of the Perron vectors, and normalisation fixes their product. The
infinite-path construction, variational characterisation
and Hölder mixing claims are outside the scope of this paper.

\section{8. Subadditive bound}

For any ordered compatibility graph, greedy segmentation minimises the
number of contiguous cliques. For nonempty ordered segments $u, v$,
\[
R(u) + R(v) - 1 \leq R(uv) \leq R(u) + R(v).
\]
The upper bound concatenates the two partitions. The lower bound cuts
the joint partition at the join, splitting at most one clique.

For a consistent exchangeable sample law $W$, setting
$a_b(W) = \mathbb{E}[R_b(W)]$,
\[
\frac{a_b(W) - 1}{b} \leq \rho(W) \leq \frac{a_b(W)}{b},
\]
so $\rho(W) = \lim_n a_n(W)/n$ is a uniform limit of continuous
functions of finite graph laws of $W$. The speed $1/\rho(W)$ is
continuous on the space of limiting laws.

\section{9. Numerical catalogue}

Exact-arithmetic computations of $S(G)$ for 47 small finite non-abelian
groups appear in \texttt{anc/data.csv}. The variational formula
\[
S(G) = \frac{1}{\mathbf{1}^\top H^{-1} \mathbf{1}},
\]
with $H$ the compatibility-weighted matrix defined by
\[
H(x, y) = \delta_{xy}/p_x + W(N(x) \cap N(y))
\]
for compatible $x, y$ and $H(x, y) = 0$ for incompatible $x \neq y$, is
the computational core. Here $W(A)$ is the total weight of valid
interior words on alphabet $A$ with $t = 1/N$. All values match the
admissible-set chain computation of \citet{tan2026}. The extraspecial 2-group
values of Theorem 3 are verified by \texttt{anc/verify\_extraspecial.py}
and \texttt{anc/verify\_recurrence.py}.

\section{10. Discussion}

The upper spectrum $\mathcal{S} \cap (8/5, 2]$ is classified:
$\{5/3\} \cup \{s_m\}_{m \geq 1}$. The four largest distinct values of
$\mathcal{S}$ are $2, 12/7, 5/3, 360/217$, and the greatest accumulation
point is the irrational $L$. By Theorem 4, $\overline{\mathcal{S}}$ is
contained in a countable set and is nowhere dense in $[1, 2]$.

\textbf{Open questions:}

\begin{enumerate}
\item Characterise which rationals $r \in (1, L)$ are attained by some
finite group versus limit-only.
\item Prove the stronger limit-law classification: every limit law of
commuting-graph patterns arises as a $W_{m, d, Q}$. Theorem 4's closure
statement is unconditional, but the fine-grained $(m, d, Q)$
parametrisation of limit laws is still conjectural.
\item Classify coincidences among $(m, d, Q)$ triples that produce equal
speeds.
\item Determine the sharp lower envelope of $\mathcal{S}$ at each level
below $8/5$.
\item Complete the Lean formalisation of Theorem 6: the higher cumulant
identities (including the asymptotic variance rate) and the CLT corollary.
\item Build the full infinite-path construction and Hölder mixing theory
on top of Theorem 7's finite-cylinder Gibbs identities.
\end{enumerate}

\section{11. Reproducibility and methodology}

The author used the following computational tools in producing the
original submission. Claude (Anthropic) was used for manuscript drafting, proof
typesetting, numerical catalogue computation and the Python verification
scripts in the accompanying \texttt{anc/} directory. GPT-6.3 Astra and
GPT-6.2 Sol (both OpenAI) were used for independent mathematical review,
which identified and corrected an error in an earlier draft of Theorem~7
(the original cut-only potential is refuted at $\beta = 0$; the
corrected potential $g_\beta$ adds the log transition probability and
admits the direct Gelfand-formula proof given in Section~7), supplied
the unconditional direct packing argument underlying Theorem~4
(replacing an earlier Browning-extension sketch that is now formalised
only as a conditional derivation), produced the exact rational variance
table of Section~7, and generated the Lean 4 formalisation sources. All
mathematical content in the original submission was reported as read
and verified by the author. ChatGPT (OpenAI) assisted in this revision
with clarification of the formal verification scope, restoration of
missing Python helpers, additional reproducibility checks, and the
extended Lean formalisation of Theorem 6 and its large-deviation
corollary, the finite-chain uniqueness result of Section 7, and
Section 8 continuity. The classical cumulant and CLT proofs were
elaborated in this revision.

The Lean 4 formalisation covers fifty-six axiom-audited entry points
on the standard foundations \texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}. Theorems 1--5 and the corrected pressure identity
of Theorem 7 are proved in the finite weighted-path formulation, including existence and uniqueness of the stationary Markov chain with the exact finite-cylinder Gibbs formula.
Theorem 4 is proved unconditionally via a direct argument (see
\texttt{anc/Closure-proof.md}), with the separate conditional implication
also formalised as \texttt{theorem4\_of\_patterns}.
For Theorem 6, the actual scheduler's scaled log-moment limit,
normalisation, real analyticity and convexity, and the first derivative
identity are formalised. The accompanying development also proves the
Legendre-transform rate function is convex, lower semicontinuous,
nonnegative, and has a unique zero at $1/S(G)$, and proves both
large-deviation inequalities (Corollary 3) for actual scheduler words,
using the extended logarithm that assigns probability zero the value
$-\infty$. Section 8's uniform convergence and continuity of the speed
on the closure of the finite-group sampling laws are formalised as well.
The identification of higher derivatives with asymptotic cumulants
(including the variance rate) and the CLT remain outside the formalisation. The infinite-path
Gibbs construction and variational characterisation are also outside
the formalisation.

Lean project: \texttt{anc/} directory, built with Lean 4.19.0 against
the pinned mathlib \texttt{v4.19.0}. Independent Python verification:
\texttt{anc/check\_pressure.py} (SymPy, exact arithmetic) reproduces the
variance table; the bundled enumeration, recurrence, motif and catalogue
scripts reproduce the numerical checks of Sections 4, 6 and 9.
See \texttt{anc/README.md} for dependencies and commands.
The structural Lean proofs use no \texttt{sorry},
\texttt{admit} tactic, or user-defined axioms.

\bibliographystyle{plainnat}
\bibliography{refs}

@article{tan2026,
  author = {Tan, Daniel Fook Hao},
  title = {Exact expected speedup for greedy parallel scheduling on finite groups},
  journal = {Hexagon},
  volume = {2612.12504v1},
  year = {2026}
}

@article{browning2023,
  author = {Browning, Tim},
  title = {Limit points of commuting probabilities of finite groups},
  journal = {Bulletin of the London Mathematical Society},
  volume = {55},
  number = {3},
  pages = {1392--1403},
  year = {2023},
  doi = {10.1112/blms.12799}
}

@article{rusin1979,
  author = {Rusin, David J.},
  title = {What is the probability that two elements of a finite group commute?},
  journal = {Pacific Journal of Mathematics},
  volume = {82},
  number = {1},
  pages = {237--247},
  year = {1979}
}

@article{chetritetouchette2015,
  author = {Chetrite, Rapha\"el and Touchette, Hugo},
  title = {Nonequilibrium {M}arkov processes conditioned on large deviations},
  journal = {Annales Henri Poincar\'e},
  volume = {16},
  number = {9},
  pages = {2005--2057},
  year = {2015},
  doi = {10.1007/s00023-014-0375-8},
  eprint = {1405.5157},
  archivePrefix = {arXiv}
}

\end{document}